\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,booktabs,microtype}
\usepackage[a4paper,hmargin=26mm,vmargin=24mm,headsep=6mm]{geometry}
\usepackage{xcolor,etoolbox}
\definecolor{ink}{HTML}{174C66}
\usepackage[unicode,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={The sign of the fourth variation of Wolff's boundary entropy},
 pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
 pdfsubject={Harmonic measure and variations of graph domains},
 pdfkeywords={Harmonic measure, Wolff snowflakes, boundary entropy, fourth variation, Lean 4}}
\newtheorem{thm}{Theorem}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathcal D}
\newcommand{\e}{\varepsilon}
\newcommand{\Qper}{Q_{\rm per}}
\newcommand{\Lper}{\Lambda_{\rm per}}
\newcommand{\av}[1]{\langle #1\rangle}
\DeclareMathOperator{\Div}{div}
\title[The fourth variation of Wolff's boundary entropy]
{The sign of the fourth variation\\ of Wolff's boundary entropy}
\newcommand{\MathSchool}{School of Mathematical Sciences, Beijing Normal University, Beijing, China}
\newcommand{\PhysicsSchool}{School of Physics and Astronomy, Beijing Normal University, Beijing, China}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\date{}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip18\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@16\p@}{}{}
\renewcommand{\@setauthors}{%
  \begingroup
    \centering
    \author@andify\authors
    \vskip 11pt
    {\fontsize{10.95}{14}\selectfont\scshape\authors\par}
    \vskip 5pt
    {\small\textsuperscript{1}\MathSchool\par
     \textsuperscript{2}\PhysicsSchool\par}
  \endgroup}
\renewcommand{\@settitle}{\begin{center}\LARGE\bfseries
  \@title\par\end{center}}
\makeatother
\begin{document}
\begin{abstract}
We resolve two conjectures of Lewis, Verchota and Vogel (2005) on Wolff's
boundary entropy in every dimension $n\ge3$. For a linear graph deformation,
we multiply an odd trigonometric polynomial in two variables by an even
cutoff to obtain zero third variation and strictly negative fourth variation.
For every nonzero smooth compactly supported velocity $f$, we construct
quadratic perturbations that decrease the fourth variation by an amount tending to
$12(n-2)\int_{\R^{n-1}} f(-\Delta)^{1/2}f\,dx>0$.
We formalize both results in Lean~4 starting from the boundary integral formulas.
\end{abstract}
\maketitle

\section{Two ways to vary a graph}
Let $m=n-1\ge2$ and $\D=C_c^\infty(\R^m;\R)$. For $f,\theta\in\D$ consider
\[
 \Omega_\e=\{(x,t)\in\R^m\times\R:t>\e f(x)+\e^2\theta(x)\}.
\]
The Green function $g_\e$ with pole at infinity is positive and harmonic in
$\Omega_\e$, vanishes on $\partial\Omega_\e$ and is normalized by
$g_\e(x,t)-t=O(1)$. Wolff's construction of snowflakes
\cite{wolff} relates the dimension of harmonic measure to the sign of
\[
 I_{f,\theta}(\e)=
 \int_{\partial\Omega_\e}|\nabla_{x,t}g_\e|\log|\nabla_{x,t}g_\e|\,d\mathcal H^m .
\]
Outside a ball, $g_\e-t$ extends by odd reflection to a bounded harmonic
function. Its Kelvin transform is $O(|y|^{2-n})$ near zero. Oddness
rules out a fundamental solution term, so the singularity is removable
and the extension vanishes at zero. Thus $g_\e-t=O(r^{1-n})$ and
$|\nabla_{x,t}g_\e|=1+O(r^{-n})$ as $r=|(x,t)|\to\infty$,
which gives absolute convergence.

Write $P_tu$ for the upper half-space Poisson extension and
$Uu=\partial_t(P_tu)|_{t=0+}$ for its upward boundary derivative.
We take $\nabla$, $\Div$ and $\Delta$ in the horizontal variables and
unmarked integrals with respect to Lebesgue measure on $\R^m$. Put $I_f=I_{f,0}$,
$C(f)=I_f'''(0)$ and $Q(f)=I_f^{(4)}(0)/24$.
Lewis, Verchota and Vogel \cite[(3--10), (3--12), (3--14), (6--4)]{lvv}
showed that $I_{f,\theta}(0)=I_{f,\theta}'(0)=I_{f,\theta}''(0)=0$ and
\begin{align}
 I_{f,\theta}'''(0)=C(f)&=\int \big[(Uf)^3-3|\nabla f|^2 Uf\big],\label{cubic}\\
 I_{f,\theta}^{(4)}(0)&=24Q(f)-L_f(\theta),\label{affine}\\
 L_f(\theta)&=12\int\big[U\theta\,(|\nabla f|^2-(Uf)^2)
                        +2Uf\,\nabla f\cdot\nabla\theta\big].\label{feedback}
\end{align}
For $f\ne0$ with $C(f)=0$, they asked whether $L_f\ne0$ (Conjecture~1)
and whether $Q(f)>0$ (Conjecture~2) \cite[p.~163]{lvv}. Their $\psi$ is our $f$.

\begin{thm}\label{negative}
There exists a nonzero $f\in\D$ with $f(-x)=-f(x)$, $C(f)=0$ and $Q(f)<0$.
\end{thm}
\begin{thm}\label{positive}
Let $\phi\in\D$ be radial with $\phi(x)=|x|^2/2$ for $|x|\le1$, and set
$\theta_R(x)=R^2\phi(x/R)$ for $R>0$. For every nonzero $f\in\D$,
\[
 \lim_{R\to\infty} L_f(\theta_R)
   =12(m-1)\int_{\R^m} f(-\Delta)^{1/2}f\,dx>0 .
\]
In particular, some $\theta\in\D$ satisfies $L_f(\theta)>0$.
\end{thm}
Theorem~\ref{negative} disproves Conjecture~2. Theorem~\ref{positive}
proves Conjecture~1 without the assumption $C(f)=0$. Differentiating
\eqref{cubic} gives $DC(f)[\theta]=-L_f(\theta)/4$, so $C$ has no nonzero
critical point.

For $f\ne0$ with $C(f)=0$, choose $\theta$ with $L_f(\theta)>0$. Varying $c$ gives
either sign for $I_{f,c\theta}^{(4)}(0)=24Q(f)-cL_f(\theta)$, hence for
$I_{f,c\theta}(\e)$ at small nonzero $\e$. For piecewise linear approximants
converging in Lipschitz norm with supports in a fixed ball, Dahlberg's estimates
give convergence of the entropies \cite[p.~141]{lvv}. Thus Wolff's criterion
\cite[Theorem~A]{lvv} gives harmonic measure of Hausdorff dimension below $m$
for positive entropy and above $m$ for negative entropy.

\newpage
\section{A negative periodic mean}\label{sec:mean}
Use $\widehat u(\xi)=\int_{\R^m} e^{-2\pi i x\cdot\xi}u(x)\,dx$.
Since $\widehat{P_tu}=e^{-2\pi t|\xi|}\widehat u$, we have
$\Lambda=-U=(-\Delta)^{1/2}$ with symbol $2\pi|\xi|$.
For $a=\Lambda f$ set
\[
 A=a^2,\qquad S=|\nabla f|^2,\qquad T=\Lambda(fa)+f\Delta f .
\]
For $u\in\D$, all polynomial moments of $|\xi|\,|\widehat u|$ are finite.
Fourier inversion and Plancherel give $\Lambda u\in C^\infty\cap L^\infty\cap L^2$.
In particular $a^3\in L^1$, $A\in L^2$ and $fa\in\D$, so $T\in L^2$ as well.

For $\theta=0$, equations (3--5) and (3--6) of \cite{lvv} give
$\partial_\e^2 g_\e|_{\e=0}=2P_t(f\,Uf)$ on $\R^m\times(0,\infty)$.
Its upward derivative at $t=0+$ is $2U(f\,Uf)=2\Lambda(fa)$.
By \cite[(3--20)]{lvv}, $I_f^{(4)}(0)$ is the integral of
\[
 12fS\Delta f+24fa\,\nabla f\cdot\nabla a
 +12(S-A)\Lambda(fa)+2A^2+12SA+6S^2 .
\]
Subtract $12\Div(fA\nabla f)$ to eliminate $\nabla a$. The flux has compact support, so
\begin{equation}\label{reduction}
 Q(f)=\int q(A,S,T),\qquad
 q(A,S,T)=\tfrac12 T(S-A)+\tfrac14 S^2+\tfrac1{12} A^2 .
\end{equation}

On $\mathbb T^2=(\R/2\pi\Z)^2$ write $\av{\cdot}$ for the mean with
respect to $(2\pi)^{-2}dz$. Define $\Qper(u)=\av{q(A,S,T)}$ by using $u$
in place of $f$ and the multiplier $\Lper e^{ik\cdot z}=|k|e^{ik\cdot z}$.

For a smooth real $u=u(x)$ of one variable, set $b=u'$, $a=\Lper u$ and $D=b^2-a^2$.
Since $b+ia$ has multiplier $i(k+|k|)$, both $b+ia$ and its square $D+2iba$ have
only positive frequencies. There $\Lper=-i\partial_x$, so taking real parts gives
$\Lper D=(2ba)'$. By self-adjointness,
\[
 \av{TD}=\av{u[a(2ba)'+b'D]}
 =\av{u(b^3/3+ba^2)'}=-\av{b^4/3+b^2a^2}.
\]
Hence $12\Qper(u)=\operatorname{Re}\av{(b+ia)^4}=0$.
For $u=\sin x+\beta\sin y$, translation by $\pi$ in $y$ makes
$\Qper(u)$ even in $\beta$. The constant and quartic terms vanish.
The coefficients of $\beta^2$ in $\av{T(S-A)},\av{S^2},\av{A^2}$ are
$1-\sqrt2$, $1/2$ and $3/2$, respectively, giving
$\Qper(u)=(3-2\sqrt2)\beta^2/4>0$ for $\beta\ne0$.

To localize the transverse wave near maxima of $|\cos x|$, set
$h_s=\sin x+\tfrac18(1+s\cos 2x)\sin y$ and take
\begin{equation}\label{profile}
 h(x,y)=h_1(x,y)=\sin x+\tfrac14\cos^2x\,\sin y .
\end{equation}
With $\tau=(\pi/2,\pi/2)$ and $z=(x,y)$, write
\[
 \widetilde h(z)=32h(z+\tau)=32\cos x+4\cos y-2\cos(2x+y)-2\cos(2x-y)
                =\sum_k b_k e^{ik\cdot z}.
\]
The weights at $\pm(1,0),\pm(0,1),\pm(2,1),\pm(2,-1)$ are $16,2,-1,-1$.
For $\widetilde h$ we have
\begin{equation}\label{blocks}
 (A_p,S_p,T_p)=\sum_{k+l=p} b_k b_l
      \big(|k||l|,-k\cdot l,|p||l|-|l|^2\big).
\end{equation}
For $32h_s(z+\tau)$ replace $-1$ by $-s$. Only the resonance
\mbox{$(1,0)+(1,0)+(0,1)-(2,1)=0$} and its reflections and permutations contribute to the
linear term. Its pair sums lie in the classes of $(1,1)$ and $(2,0)$. Summing these classes
in \eqref{blocks} and dividing by $32^4$ gives the linear term
$\tfrac{3s}{512}(\sqrt{10}-\sqrt{2}-2)$ in $\Qper(h_s)$, negative for $s>0$ since $\sqrt{10}<2+\sqrt{2}$.

The table lists the eight reflection classes of pair sums at $s=1$, with $d_p$ their sizes.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}ccrrr@{}}
\toprule
$p$ & $d_p$ & $A_p$ & $S_p$ & $T_p$\\
\midrule
$(0,0)$&1&$540$&$540$&$-540$\\
$(0,2)$&2&$14$&$2$&$-6+4\sqrt{5}$\\
$(1,1)$&4&$64-32\sqrt{5}$&$-64$&$32+48\sqrt{2}-16\sqrt{10}$\\
$(2,0)$&2&$256-8\sqrt{5}$&$-264$&$272-8\sqrt{5}$\\
$(2,2)$&4&$-4\sqrt{5}$&$4$&$12-4\sqrt{2}-4\sqrt{10}$\\
$(3,1)$&4&$-32\sqrt{5}$&$64$&$96-80\sqrt{2}-16\sqrt{10}$\\
$(4,0)$&2&$10$&$-6$&$-10+8\sqrt{5}$\\
$(4,2)$&4&$5$&$-5$&$5$\\
\bottomrule
\end{tabular}
\end{center}
The entries agree at $p$ and $-p$, so $32^4\Qper(h)=\sum_p d_p q(A_p,S_p,T_p)$ by orthogonality. Thus
\begin{equation}\label{margin}
 \Qper(h)=\frac{1169-2060\sqrt{2}+775\sqrt{5}-4\sqrt{10}}{65536}<-\frac1{4096}.
\end{equation}
The coefficient of $\sqrt{2}$ in the numerator is \mbox{$-2060=-1088-12-960$} from
$(1,1)$, $(2,2)$ and $(3,1)$, respectively. In $\tfrac12 d_pT_p(S_p-A_p)$ use
$\sqrt{5}\sqrt{10}=5\sqrt{2}$ and divide by $32^4/65536=16$.
The bounds $1000\sqrt{2}>1414$, $1000\sqrt{5}<2237$, $1000\sqrt{10}>3162$
put the numerator below $-22813/1000<-16$. Lean verifies the table, the linear term
and \eqref{margin} (see the formalization note in Section~\ref{sec:test}).

\newpage
\section{A compact velocity with zero cubic variation}
\begin{proof}[Proof of Theorem~\ref{negative}]
Fix a real even $\chi\in\D$ equal to one near the origin. For $R>0$ set
\[
 f_R(X)=\chi(X/R)\,h(2\pi X_1,2\pi X_2),\qquad X\in\R^m.
\]
Each $f_R$ is odd since $h(-z)=-h(z)$, and $\partial_1 f_R(0)=2\pi$.
The Poisson kernel is even, so $Uf_R$ is odd. Since $\nabla f_R$ is even,
the integrand in \eqref{cubic} is odd and integrable. Thus $C(f_R)=0$ for every $R>0$.

To transfer the strict sign in \eqref{margin} we prove
\begin{equation}\label{limit}
 \lim_{R\to\infty}\frac{Q(f_R)}{(2\pi)^4 R^m}
   =\Qper(h)\int_{\R^m}\chi(X)^4\,dX.
\end{equation}
Since $\Lambda$ need not commute with the cutoff, we localize the entire Fourier integral for \eqref{reduction}.

For $\xi_1+\xi_2+\xi_3+\xi_4=0$ write
\[
 A_{ij}=|\xi_i||\xi_j|,\qquad S_{ij}=-\xi_i\cdot\xi_j,\qquad
 T_{ij}=|\xi_i+\xi_j||\xi_j|-|\xi_j|^2,
\]
and define
\[
 M(\xi_1,\xi_2,\xi_3,\xi_4)=
 \tfrac12 T_{12}(S_{34}-A_{34})+\tfrac14 S_{12}S_{34}
                              +\tfrac1{12} A_{12}A_{34}.
\]
For example, $\Lambda(f\Lambda f)$ contributes
$(2\pi)^2|\xi_1+\xi_2||\xi_2|$ and $f\Delta f$ contributes
$-(2\pi)^2|\xi_2|^2$. For each real field $H\in\{A,S,T\}$ we have
$\overline{\widehat H(\eta)}=\widehat H(-\eta)$. Plancherel thus pairs opposite frequencies
in \eqref{reduction}, and the Fourier product formula gives
\begin{equation}\label{fourier}
 \frac{Q(f)}{(2\pi)^4}
 =\int_{(\R^m)^3} M(\xi_1,\xi_2,\xi_3,\xi_4)
      \prod_{j=1}^4\widehat f(\xi_j)\,d\xi_1\,d\xi_2\,d\xi_3,
 \qquad \xi_4=-\sum_{j=1}^3\xi_j .
\end{equation}
The fields $A,S,T$ lie in $L^2$. The symbol $M$, a polynomial in norms and inner products,
is continuous even when a pair sum vanishes. Its growth is at most quartic, so
\eqref{fourier} converges absolutely by the rapid decay of $\widehat f$.

Write $h(z)=\sum_k c_k e^{ik\cdot z}$, embedding $k$ in $\R^m$ by appending zeros. Then
\[
 \widehat f_R(\xi)=R^m\sum_k c_k\,\widehat\chi\big(R(\xi-k)\big).
\]
Fix a tuple $\mathbf k=(k_1,k_2,k_3,k_4)$ in \eqref{fourier}, put
$K=\sum_{j=1}^4 k_j$ and substitute $\xi_j=k_j+\eta_j/R$ for $j\le3$.
The four factors $R^m$ and the Jacobian $R^{-3m}$ leave $R^m$.
After division by this factor the four cutoff terms are
\[
 \widehat\chi(\eta_1)\widehat\chi(\eta_2)\widehat\chi(\eta_3)
 \widehat\chi(-RK-\eta_1-\eta_2-\eta_3).
\]
Only the last cutoff contains $RK$. For $R\ge1$ we have
$|\xi_j|\le |k_j|+|\eta_j|$ for $j\le3$ and
$|\xi_4|\le\sum_{j=1}^3(|k_j|+|\eta_j|)$.
Since $\|\widehat\chi\|_\infty\le\|\chi\|_1$, an integrable majorant
independent of $R\ge1$ is
\[
 C_{\mathbf k,\chi}\bigg(1+\sum_{j=1}^3|\eta_j|\bigg)^4
                    \prod_{j=1}^3|\widehat\chi(\eta_j)|.
\]
If $K\ne0$, the last cutoff tends to zero by rapid decay.
If $K=0$, the symbol tends to $M(k_1,k_2,k_3,k_4)$, and the integral of
the cutoff product is the fourfold convolution
\[
 (\widehat\chi*\widehat\chi*\widehat\chi*\widehat\chi)(0)
    =\mathcal F(\chi^4)(0)=\int_{\R^m}\chi(X)^4\,dX .
\]
Dominated convergence thus gives the limit in \eqref{limit} as
\[
 \bigg(\int\chi^4\bigg)
 \sum_{k_1+\cdots+k_4=0} c_{k_1}c_{k_2}c_{k_3}c_{k_4}
                         M(k_1,k_2,k_3,k_4).
\]
Appending zeros preserves lengths and inner products. In the plane
$c_k=32^{-1}e^{-ik\cdot\tau}b_k$, so the phases cancel when $K=0$.
Grouping by $p=k_1+k_2$ in \eqref{blocks} gives
$32^{-4}\Qper(\widetilde h)=\Qper(h)$ for the sum. This proves \eqref{limit}.
Since $\int\chi^4>0$, \eqref{margin} gives $Q(f_R)<0$ for all large~$R$.
\end{proof}

\begin{remark}[The planar case]
For $n=2$, the Kelvin transform of the odd reflection of $g_\e-t$ is bounded
near zero, so it extends harmonically and vanishes there by oddness.
Thus $g_\e-t=O(r^{-1})$, and interior estimates give $O(r^{-1-j})$ for its derivatives
of orders $j=1,2$. By Hopf's lemma $\partial_tg_\e>0$ on the graph.
Since $\partial_tg_\e\to1$ at infinity, the maximum principle gives $\partial_tg_\e>0$
in $\Omega_\e$. Hence $\partial_xg_\e-i\partial_tg_\e$ is holomorphic and nonvanishing,
so $w=\log|\nabla_{x,t}g_\e|$ is harmonic. In Green's second identity for $g_\e,w$
on $\Omega_\e\cap B(0,r)$, the outer arc contributes $O(r^{-1})$ since $w=O(r^{-2})$
and $|\nabla_{x,t}w|=O(r^{-3})$. On the graph $\partial_\nu g_\e=-|\nabla_{x,t}g_\e|$
for the outward normal $\nu$. Letting $r\to\infty$ gives $I_{f,\theta}(\e)=0$,
in agreement with the factor $m-1$ in Theorem~\ref{positive}.
\end{remark}

\newpage
\section{A quadratic test for a prescribed velocity}\label{sec:test}
\begin{proof}[Proof of Theorem~\ref{positive}]
Write $a=\Lambda f$ and $B=|\nabla f|^2-a^2$. Since $B\in L^1$,
$\Lambda\theta\in L^\infty$ and $\nabla f$ has compact support,
\eqref{feedback} splits into two absolutely convergent integrals,
\begin{equation}\label{split}
 L_f(\theta)=-12\int (\Lambda\theta) B
             -24\int a\,\nabla f\cdot\nabla\theta .
\end{equation}
For large $R$, $\nabla\theta_R(x)=x$ on $\operatorname{supp}\nabla f$.
To evaluate the second integral, put $F(b)=\int f(bx)a(x)\,dx$ for $b>0$.
Self-adjointness and homogeneity of $\Lambda$ give
\[
 F(b)=\int f(x)\,b\,a(bx)\,dx=b^{1-m}F(1/b).
\]
Near $b=1$, the functions $f(b\,\cdot)$ and their $b$-derivatives are uniformly
bounded with common compact support. Differentiating at $b=1$ gives
$F'(1)=(1-m)F(1)-F'(1)$, whence
\begin{equation}\label{euler}
 2\int a(x)\,x\cdot\nabla f(x)\,dx=2F'(1)=(1-m)F(1).
\end{equation}
By Plancherel, $F(1)=2\pi\int |\xi|\,|\widehat f(\xi)|^2\,d\xi>0$,
since $f\ne0$ and the origin has measure zero.

For the first integral, $\Lambda\theta_R(x)=R(\Lambda\phi)(x/R)$ by scaling.
Plancherel gives $\int B=\int |\nabla f|^2-\int|\Lambda f|^2=0$, so we may
subtract $R(\Lambda\phi)(0)$. Evenness gives $\nabla\Lambda\phi(0)=0$.
Fourier inversion bounds each second derivative along a unit direction by
$(2\pi)^3\int|\xi|^3|\widehat\phi(\xi)|\,d\xi$. Taylor's theorem now gives
\begin{equation}\label{moment}
 \left|\int(\Lambda\theta_R)B\right|
 \le \frac{C_\phi}{R}\int |x|^2|B(x)|\,dx .
\end{equation}
To check finiteness, take $r>0$ with $\operatorname{supp}f\subset\{|x|<r\}$.
For $|x|>2r$ we have $f(x)=0$, and the one-sided difference quotient of
the Poisson integral gives
\[
 a(x)=-\frac{\Gamma((m+1)/2)}{\pi^{(m+1)/2}}
          \int\frac{f(y)}{|x-y|^{m+1}}\,dy=O_f(|x|^{-m-1}).
\]
Since $|x-y|\ge |x|/2$ on $\operatorname{supp}f$, the limit passes through
the integral. Thus $B(x)=-a(x)^2=O_f(|x|^{-2m-2})$ for $|x|>2r$.
In polar coordinates the tail in \eqref{moment} is bounded by a constant times
\[
 \int_{2r}^\infty s^2\,s^{-2m-2}s^{m-1}\,ds
   =\int_{2r}^\infty s^{-m-1}\,ds<\infty.
\]
Local boundedness handles the remaining ball. Combining \eqref{split}--\eqref{moment} gives
\[
 L_f(\theta_R)=12(m-1)\int_{\R^m} f\Lambda f\,dx+O_{f,\phi}(R^{-1}).
\]
The limit is positive for $m\ge2$, so every sufficiently large $R$ works.
\end{proof}

\medskip
\begingroup\small\raggedright
\noindent\textit{Formalization.}
The Lean proofs start with the Poisson trace and the integrals identified
as shape derivatives in \cite[\S\S3, 6]{lvv}. In the \texttt{WolffQuartic}
namespace, \texttt{lvv\_secondConjecture\_integrable} proves Theorem~\ref{negative}
with absolute integrability in \eqref{cubic} and \texttt{primaryFourth} equal to $24Q$.
For Theorem~\ref{positive}, \texttt{radialFeedback\_limit\_pos} gives the limit
and \texttt{exists\_positive\_originalFeedback} gives existence.
These theorems use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\smallskip
\noindent The files \texttt{checks/Table.lean} and \texttt{WolffQuartic/Exact.lean} verify the table,
the linear term in Section~\ref{sec:mean} and the bound in \eqref{margin}.
The accompanying proof archive (\texttt{anc/} in the arXiv source package) uses Lean~4.36.0
and Mathlib \texttt{fc4f59e577fe}. The SHA-256 digest of \texttt{SHA256SUMS.txt} begins with
\texttt{4b759a429d74ca20}. The complete proofs are available at commit
\href{https://github.com/alizeisnotalice/wolff-quartic-lean/tree/e573d3d95a19e1e41e36b4d78ebe18475f2b2860}{\texttt{e573d3d95a19}}
of \url{https://github.com/alizeisnotalice/wolff-quartic-lean}. Tag
\href{https://github.com/alizeisnotalice/wolff-quartic-lean/tree/v1.0.0}{\texttt{v1.0.0}}
includes the same proofs and this preprint.
The corresponding Palomar-compatible Lean 4 source is available at \href{https://github.com/alizeisnotalice/Lean-Formalizations/tree/5b28f5aeaecb067bb9d8274eab75ec46d84f496a/the-sign-of-the-fourth-variation-of-wolffs-boundary-entropy}{this fixed repository version}.

\smallskip
\noindent\textit{Use of AI.}
OpenAI Codex assisted with drafting, symbolic calculations and supplementary Lean proofs.
The authors are responsible for the entire paper, including the proofs.
\par\endgroup

\end{document}